\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\mathrm d}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\AR}{\operatorname{AR}}
\title{Counterexamples to pole order \(E_2\)-degeneration\\
and top computability for hyperplane arrangements}
\hypersetup{pdftitle={Counterexamples to pole order E2-degeneration and top computability for hyperplane arrangements},pdfauthor={Qiyue Tang}}
\author{Qiyue Tang}
\date{December 8, 2026}
\begin{document}
\maketitle
\begin{abstract}
We disprove Dimca and Sticlaru's pole order \(E_2\)-degeneration and
top-computability conjectures (2017) for hyperplane arrangements and
free locally quasihomogeneous hypersurfaces.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\pdfbookmark[1]{\contentsname}{toc}
\tableofcontents

\section{Introduction}

Let \(f\) be a reduced homogeneous polynomial of degree \(d\) on
\(\C^{n+1}\), and let \(\mathcal F_f=f^{-1}(1)\) be its Milnor fiber.
The pole order spectral sequence computes the monodromy eigenspaces of
\(\widetilde H^\bullet(\mathcal F_f,\C)\), together with their pole order
filtration, from the Koszul complex of the partial derivatives of \(f\).
Its first differential is induced by exterior differentiation.
Degeneration at \(E_2\) therefore makes the filtered cohomology accessible
through polynomial syzygies and linear algebra.

The relation between logarithmic differential forms and the pole order
filtration was studied by Terao in 1978 \cite{Terao78}. Kyoji Saito's
theory of logarithmic vector fields subsequently supplied the determinant
criterion for freeness \cite[Theorem~(1.8)]{KSaito80}. These two subjects
meet naturally for hyperplane arrangements: their defining equations are
products of linear forms, their local equations are homogeneous, and a
free module of logarithmic vector fields gives explicit generators for
the Jacobian syzygies. The homogeneous setting alone does not force
\(E_2\)-degeneration. Dimca's study of weighted homogeneous Milnor
fibrations already included homogeneous counterexamples outside the
arrangement setting \cite[Remark~3.11]{Dimca90}.

The algebraic description of the filtration was developed further by
Dimca and Saito \cite{DimcaSaito} and by Dimca and Sticlaru
\cite{DSKoszul}. Morihiko Saito proved \(E_2\)-degeneration for
essential reduced hypersurfaces of degree at least three in projective
space of dimension at least two, with isolated weighted homogeneous
singularities \cite[Theorem~2]{SaitoWH}. In particular, this covers
essential reduced arrangements of lines in \(\PP^2\).
Essential arrangements of planes in \(\PP^3\) have
positive-dimensional singular loci, so they form the next case beyond
that theorem.

In 2017, Dimca and Sticlaru proposed that the pole order spectral
sequence degenerates at \(E_2\) for every projective hyperplane
arrangement and every free locally quasihomogeneous projective
hypersurface \cite[Conjecture~1.1]{DS17}. Their computations supported
this assertion for several families. They also formulated a weaker
top-computability conjecture: certain second-page dimensions should
already determine the top Milnor-fiber cohomology
\cite[Definition~3.6 and Conjecture~3.8]{DS17}.

For strongly free, locally positively weighted homogeneous divisors
in \(\PP^3\), Morihiko Saito proved \(E_3\)-degeneration
\cite[Theorem~4.10]{SaitoRoots}. He then proved \(E_3\)-degeneration for
every essential reduced arrangement in four variables
\cite[Theorem~1]{Saito19}. The latter theorem also gives high-degree
vanishing on the second page, termed almost \(E_2\)-degeneration.
These vanishing bounds leave room for a nonzero second differential
in lower degrees. Sticlaru notes the known \(E_3\)-degeneration in the
four-variable case and distinguishes the ordinary pole order spectrum
from Saito's modified spectrum \cite[Remark~6.5]{Sticlaru26}.

We give an explicit counterexample. Let \(\Omega^\bullet\) denote
polynomial differential forms, graded by assigning degree one to
each coordinate and each coordinate differential. For \(1\le k<d\),
we use the spectral-sequence indices of \cite[\S2]{DS17}; in particular,
\[
 E_1^{s,t}(f)_k
 =H^{s+t+1}(\Omega^\bullet,\dd f\wedge)_{td+k},
 \qquad \lambda=\exp(-2\pi i k/d).
\]
\begin{theorem}\label{thm:main}
For coordinates \(x,y,z,w\) on \(\C^4\), set
\[
 q(t)=t(t-x)(t-2x),\qquad
 p(x,w)=\prod_{\nu=1}^4(w^2-\nu^2x^2),
 \qquad
 f=xq(y)q(z)(y-z)p(x,w).
\]
The equation \(f=0\) defines an essential free arrangement of sixteen
planes in \(\PP^3\), with central exponents \((1,3,4,8)\).
Its ordinary pole order spectral sequence has a nonzero differential
\[
 d_2:E_2^{1,1}(f)_{12}\longrightarrow E_2^{3,0}(f)_{12}.
\]
More precisely, for
\[
 a=\bigl(2x(y+z)-3yz\bigr)w^6\,
       \dd x\wedge\dd y\wedge\dd z\wedge\dd w
\]
there is an explicit polynomial three-form \(B\) of total degree \(28\)
such that
\[
 d_2[B]=\frac34[a]\ne0.
\]
The corresponding monodromy eigenvalue is \(i\).
\end{theorem}

The proof identifies the entire boundary space in the target and
separates \(a\) from it by the sum of two coefficients. A polynomial
three-form satisfying \(\dd f\wedge B=0\) and \(\dd B=fa\) then gives
the differential through an explicit lift in the ordinary
Gauss--Manin complex. Section~\ref{sec:family} extends the construction
to degree \(d=m+8\) for every \(m\ge8\) divisible by four, with arbitrary
distinct slopes in the last factor. Section~\ref{sec:consequences}
deduces the failure of both conjectures and shows that these examples
attain the \(E_3\) degeneration-page bound.

\section{An ordinary two-step transgression}\label{sec:transgression}

Write \(S=\C[x,y,z,w]\), and let \(S_r\) be its homogeneous degree-\(r\)
part, with \(S_r=0\) for \(r<0\). Let \(\Omega^j\) be the \(S\)-module
of polynomial \(j\)-forms, graded by
\(\deg x=\deg\dd x=\cdots=\deg w=\deg\dd w=1\).
The subscript in \(\Omega^j_k\) denotes total degree. Exterior
differentiation \(\dd\) preserves this degree.
For a homogeneous \(f\in S\) of degree \(d>0\), put
\[
 A_f^j=\ker(\dd f\wedge:\Omega^j\longrightarrow\Omega^{j+1}).
\]
We write \((A_f^j)_k=A_f^j\cap\Omega^j_k\).
The ordinary Gauss--Manin complex and its decreasing filtration are
\begin{align}
 C_f^j&=\Omega^j[\partial_t],\qquad \deg\partial_t=-d,\nonumber\\
 \mathcal D(\omega\partial_t^b)
   &=(\dd\omega)\partial_t^b-(\dd f\wedge\omega)\partial_t^{b+1},
       \qquad b\ge0,\label{eq:complex}\\
 P'^p C_f^j&=\bigoplus_{0\le b\le j-p}\Omega^j\partial_t^b.
       \label{eq:filtration}
\end{align}
Thus \(\mathcal D\) preserves \(P'\). If the spectral sequence of this
filtered cochain complex has raw indices \((p,q)\), the convention of
\cite[\S2]{DS17} is \((s,t)=(p-1,q)\). Its differentials have bidegree
\((r,1-r)\), and its limit is
\begin{equation}\label{eq:limit}
 E_\infty^{s,t}(f)_k
   =\Gr_P^s\widetilde H^{s+t}(\mathcal F_f,\C)_\lambda,
 \qquad \lambda=\exp(-2\pi i k/d).
\end{equation}
Here \(P\) is the induced pole order filtration,
\(\Gr_P^sH=P^sH/P^{s+1}H\), and the subscript
\(\lambda\) denotes the monodromy eigenspace.
We use \(0<k<d\), where the following description retains the ordinary
truncation explicitly:
\begin{equation}\label{eq:graded}
 \Gr_{P'}^p(C_f^j)_k=
 \begin{cases}
 \Omega^j_{k+(j-p)d}\partial_t^{j-p},&j\ge p,\\
 0,&j<p.
 \end{cases}
\end{equation}
The associated-graded differential is \(-\dd f\wedge\).

At raw position \((4,0)\), there is no incoming associated-graded
term and there are no five-forms. Its first-page term is
\(\Omega^4_k\). The term supplying its \(d_1\)-boundaries is
\((A_f^3)_k\), at raw position \((3,0)\), and \(d_1\) is exterior
differentiation. Consequently
\begin{equation}\label{eq:target}
 E_2^{3,0}(f)_k=\Omega^4_k/\dd((A_f^3)_k).
\end{equation}
For the source at raw position \((2,1)\), the first page is
\((A_f^3)_{k+d}/(\dd f\wedge\Omega^2_k)\). Its incoming first
differential is induced by \(\eta\mapsto\dd\eta\), with
\(\eta\in (A_f^2)_{k+d}\). Its outgoing first differential vanishes
precisely when \(\dd\beta\in\dd f\wedge\Omega^3_k\). Hence
\begin{equation}\label{eq:source}
 E_2^{1,1}(f)_k=
 \frac{\{\beta\in (A_f^3)_{k+d}:
                   \dd\beta\in\dd f\wedge\Omega^3_k\}}
      {\dd((A_f^2)_{k+d})+\dd f\wedge\Omega^2_k}.
\end{equation}
The ordinary initial terms agree here with their Koszul description
because \(\Omega^j_{k-d}=0\).

\begin{lemma}\label{lem:transgression}
Let \(f\in S\) be homogeneous of degree \(d>0\), and let \(0<k<d\).
Suppose that \(a\in\Omega^4_k\) has nonzero class in
\(\Omega^4_k/\dd((A_f^3)_k)\), and that
\[
 B\in (A_f^3)_{k+d},\qquad \dd B=fa.
\]
Then \(B\) represents a nonzero class in \(E_2^{1,1}(f)_k\), and
\[
 d_2[B]=\frac{k}{d}[a]\ne0.
\]
\end{lemma}

\begin{proof}
Let \(E=x\partial_x+y\partial_y+z\partial_z+w\partial_w\) be the Euler
vector field, let \(\iota_E\) denote contraction, and put
\(\gamma=d^{-1}\iota_Ea\in\Omega^3_k\).
Contracting \(\dd f\wedge a=0\) and using \(E(f)=d\cdot f\) gives
\[
 0=\iota_E(\dd f\wedge a)
   =d\cdot fa-\dd f\wedge\iota_Ea,\qquad
 \dd f\wedge\gamma=fa.
\]
Cartan's formula and homogeneity give
\[
 \dd\gamma
 =\frac1d\bigl(\mathcal L_Ea-\iota_E\dd a\bigr)
 =\frac{k}{d}a,
\]
where \(\mathcal L_E\) is the Lie derivative; \(\dd a=0\) because
\(a\) is a four-form. Thus \(B\) satisfies the numerator condition in
\eqref{eq:source}. The actual filtration pieces are
\[
 (P'^2C_f^3)_k=\Omega^3_k\oplus\Omega^3_{k+d}\partial_t,\quad
 (P'^3C_f^3)_k=\Omega^3_k,\quad
 (P'^4C_f^4)_k=\Omega^4_k.
\]
The lift \(B\partial_t+\gamma\) therefore has differential
\begin{align*}
 \mathcal D(B\partial_t+\gamma)
 & =-(\dd f\wedge B)\partial_t^2
       +(\dd B-\dd f\wedge\gamma)\partial_t+\dd\gamma\\
 & =\frac{k}{d}a.
\end{align*}
This is a jump from raw filtration degree \(2\) to degree \(4\).
By the definition of the second differential and \eqref{eq:target},
it gives \(d_2[B]=(k/d)[a]\).

To verify the source class directly, suppose that it is zero.
Equation~\eqref{eq:source} supplies
\(\eta\in (A_f^2)_{k+d}\) and \(\xi\in\Omega^2_k\) with
\(B=\dd\eta+\dd f\wedge\xi\).
Differentiating yields \(\dd B=-\dd f\wedge\dd\xi\), so
\(\gamma+\dd\xi\in (A_f^3)_k\). It follows that
\[
 \frac{k}{d}a=\dd\gamma=\dd(\gamma+\dd\xi)
                  \in\dd((A_f^3)_k).
\]
Since \(k/d\ne0\), this contradicts the hypothesis on \(a\).
\end{proof}

\section{Logarithmic fields and all Jacobian syzygies}\label{sec:fields}

For this section let \(m\ge1\), let \(a_1,\ldots,a_m\in\C\) be
pairwise distinct, and set
\begin{equation}\label{eq:general-f}
 q(t)=t(t-x)(t-2x),\qquad
 p(x,w)=\prod_{\nu=1}^m(w-a_\nu x),\qquad
 f=xq(y)q(z)(y-z)p,\qquad d=m+8.
\end{equation}
Here \(t\) is a polynomial indeterminate, so \(q\in\C[x,t]\).
The \(d\) displayed linear factors are pairwise nonproportional.
The normals of \(x,y,z,w-a_1x\) are independent; hence the arrangement
is essential.

A polynomial vector field \(\delta\) is logarithmic along \(f=0\)
if \(\delta(f)\in fS\). Write
\(\Der(-\log f)\) for their \(S\)-module.
For a product of distinct linear factors this condition is equivalent
to \(\delta(\ell)\in\ell S\) for each factor \(\ell\): reducing
\(\delta(f)\) modulo \(\ell\) gives
\(\delta(\ell)(f/\ell)=0\) in the integral domain \(S/(\ell)\),
where \(f/\ell\ne0\). The converse follows by the product rule.

Consider the fields
\begin{equation}\label{eq:log-fields}
 E=x\partial_x+y\partial_y+z\partial_z+w\partial_w,\quad
 u=q(y)\partial_y+q(z)\partial_z,\quad
 v=yq(y)\partial_y+zq(z)\partial_z,\quad
 \tau=p\partial_w.
\end{equation}
They are logarithmic. Indeed, \(E(\ell)=\ell\) for every linear
factor. The fields \(u,v\) kill \(x\) and the factors of \(p\).
For \(b\in\{0,1,2\}\), their values on \(y-bx\) are \(q(y)\) and
\(yq(y)\), respectively, both divisible by \(y-bx\); the same holds
for \(z-bx\). Their values on \(y-z\) are \(q(y)-q(z)\) and
\(yq(y)-zq(z)\), which are divisible by \(y-z\). Finally,
\(\tau\) kills the remaining factors and takes each \(w-a_\nu x\)
to the multiple \(p\).

\begin{proposition}\label{prop:bases}
The fields \(E,u,v,\tau\) form an \(S\)-basis of
\(\Der(-\log f)\). The module
\[
 \AR(f)=\{\delta\in\Der_{\C}(S):\delta(f)=0\}
\]
has the homogeneous \(S\)-basis
\begin{equation}\label{eq:syz}
 U=du-c_1E,\qquad V=dv-c_2E,\qquad T=d\tau-p_wE,
\end{equation}
whose coefficient degrees are \(3,4,m\), respectively. Here
\(p_w=\partial p/\partial w\), and
\begin{align}
 c_1&=\frac{u(f)}f
   =4(y^2+z^2)+yz-9x(y+z)+6x^2,\label{eq:c1}\\
 c_2&=\frac{v(f)}f
   =4(y^3+z^3)+y^2z+yz^2
      -9x(y^2+z^2)-3xyz+4x^2(y+z).\label{eq:c2}
\end{align}
\end{proposition}

\begin{proof}
The coefficient determinant, in coordinate order \(x,y,z,w\), is
\[
 \det(E,u,v,\tau)
 =xp\det\begin{pmatrix}q(y)&yq(y)\\q(z)&zq(z)\end{pmatrix}
 =-xq(y)q(z)(y-z)p=-f.
\]
We give the generation argument of the determinant criterion
\cite[Theorem~(1.8)(ii)]{KSaito80}. Let \(\delta\) be logarithmic.
Over the fraction field of \(S\), Cramer's rule expresses \(\delta\)
in these four columns with denominator \(-f\).
For each linear factor \(\ell\), all four original columns and
\(\delta\), reduced modulo \(\ell\), lie in the kernel of the
nonzero linear functional \(\dd\ell\). Over the fraction field of
\(S/(\ell)\) this kernel has dimension three. Every Cramer numerator
therefore vanishes modulo \(\ell\). Each distinct prime factor of \(f\)
divides every numerator, so \(f\) divides every numerator.
The four coefficients in the expansion of \(\delta\) belong to \(S\).
The nonzero determinant also proves independence.

Differentiating the factors of \(f\) gives
\[
 c_1=q'(y)+q'(z)+\frac{q(y)-q(z)}{y-z},\qquad
 c_2=yq'(y)+zq'(z)+\frac{yq(y)-zq(z)}{y-z}.
\]
Expanding \(q(t)=t^3-3xt^2+2x^2t\) gives
\[
\begin{aligned}
 q'(t)&=3t^2-6xt+2x^2,\\
 \frac{q(y)-q(z)}{y-z}
   &=y^2+yz+z^2-3x(y+z)+2x^2,\\
 \frac{yq(y)-zq(z)}{y-z}
   &=y^3+y^2z+yz^2+z^3\\
   &\quad-3x(y^2+yz+z^2)+2x^2(y+z).
\end{aligned}
\]
Substitution gives \eqref{eq:c1}--\eqref{eq:c2}.
Also \(E(f)=d\cdot f\) and
\(\tau(f)=p_w f\).
If \(\delta=b_0E+b_1u+b_2v+b_3\tau\), then
\[
 \delta(f)=\bigl(db_0+c_1b_1+c_2b_2+p_wb_3\bigr)f.
\]
Thus \(\delta(f)=0\) precisely when
\[
 \delta=\frac{b_1}{d}U+\frac{b_2}{d}V+\frac{b_3}{d}T.
\]
Independence follows from that of \(E,u,v,\tau\).
\end{proof}

The arrangement is consequently free, with central exponents
\((1,3,4,m)\), meaning the coefficient degrees of a homogeneous
logarithmic basis. It is locally quasihomogeneous: in an affine
chart centered at a point, the factors through that point become
linear forms, while the other factors are units. A reduced local
equation is the product of those linear forms, homogeneous with
all weights one.

Put \(\vol=\dd x\wedge\dd y\wedge\dd z\wedge\dd w\).
For a field \(\delta=\delta_x\partial_x+\delta_y\partial_y+
\delta_z\partial_z+\delta_w\partial_w\), define
\[
 \Div(\delta)=\partial_x\delta_x+\partial_y\delta_y+
              \partial_z\delta_z+\partial_w\delta_w.
\]
Expanding
\[
 \iota_\delta\vol
 =\delta_x\,\dd y\wedge\dd z\wedge\dd w
 -\delta_y\,\dd x\wedge\dd z\wedge\dd w
 +\delta_z\,\dd x\wedge\dd y\wedge\dd w
 -\delta_w\,\dd x\wedge\dd y\wedge\dd z
\]
gives
\begin{equation}\label{eq:contraction}
 \dd f\wedge\iota_\delta\vol=\delta(f)\vol,\qquad
 \dd(\iota_\delta\vol)=\Div(\delta)\vol.
\end{equation}
The contraction identifies \(\AR(f)\) with \(A_f^3\).
A homogeneous three-form of total degree \(k\) corresponds to a
vector field of coefficient degree \(k-3\). Proposition~\ref{prop:bases}
therefore describes every element of \((A_f^3)_k\) by multipliers
\begin{equation}\label{eq:multipliers}
 h_U\in S_{k-6},\qquad h_V\in S_{k-7},\qquad
 h_T\in S_{k-m-3}.
\end{equation}
For such homogeneous multipliers the divergences are
\begin{align}
 \Div(h_UU)&=d\,u(h_U)+(d\Div u-kc_1)h_U,\label{eq:divU}\\
 \Div(h_VV)&=d\,v(h_V)+(d\Div v-kc_2)h_V,\label{eq:divV}\\
 \Div(h_TT)&=dp\,\partial_wh_T+(d-k)p_wh_T.\label{eq:divT}
\end{align}
For example,
\(\Div(h_Uc_1E)=E(h_Uc_1)+4h_Uc_1=kh_Uc_1\),
because \(\deg h_U=k-6\) and \(\deg c_1=2\).
The same calculation uses \(\deg c_2=3\) and \(\deg p_w=m-1\)
for the other two formulas. Equations~\eqref{eq:contraction} and
\eqref{eq:multipliers} show that these divergences exhaust all target
boundaries.

\section{The sixteen-plane counterexample}\label{sec:example}

Specialize to \(m=8\) and
\(p=\prod_{\nu=1}^4(w^2-\nu^2x^2)\), so \(d=16\).
Set
\begin{equation}\label{eq:target-form}
 Q=2x(y+z)-3yz,\qquad a=Qw^6\vol\in\Omega^4_{12}.
\end{equation}
For a monomial \(M\), write \([M]b\) for its coefficient in a
polynomial \(b\). Define the linear functional on \(S_8\) by
\begin{equation}\label{eq:ell}
 \ell(b)=[yzw^6]b+[xzw^6]b.
\end{equation}
It satisfies \(\ell(Qw^6)=-3+2=-1\).

\begin{lemma}\label{lem:target-nonzero}
The class of \(a\) in \(E_2^{3,0}(f)_{12}\) is nonzero.
\end{lemma}

\begin{proof}
By \eqref{eq:target} and \eqref{eq:multipliers}, it suffices to show
that \(\ell\) annihilates the divergences of \(h_UU,h_VV,h_TT\) for
\[
 h_U\in S_6,\qquad h_V\in S_5,\qquad h_T\in S_1.
\]
The operator on the right of \eqref{eq:divU} preserves the exponent
of \(w\) in each monomial: \(u\) differentiates only \(y,z\), and
\(\Div u,c_1\) contain only \(x,y,z\). Among degree-six monomials,
only \(w^6\) can contribute to the two coefficients in \eqref{eq:ell}.
For this input \(u(w^6)=0\), and
\[
 \Div(w^6U)
   =4(4\Div u-3c_1)w^6,\qquad
 4\Div u-3c_1=-3yz+3x(y+z)-2x^2.
\]
The selected coefficients sum to \(4(-3+3)=0\).
The operator in \eqref{eq:divV} also preserves the \(w\)-exponent;
every input has \(w\)-degree at most five. Its pairing with \(\ell\)
is therefore zero.

For the third family, \eqref{eq:divT} reads
\[
 \Div(h_TT)=16p\,\partial_wh_T+4p_wh_T.
\]
It suffices to test \(h_T=x,y,z,w\). For \(x,y,z\), the first term
vanishes and \(p_w\) has only odd powers of \(w\), because \(p\)
is even in \(w\). Thus neither selected coefficient occurs.
For \(h_T=w\), the polynomial \(16p+4wp_w\) involves only \(x,w\),
so the pairing is again zero. This proves that every boundary has
zero pairing, whereas \(a\) has pairing \(-1\).
\end{proof}

We next construct the source. With \(c_1,c_2\) as in
\eqref{eq:c1}--\eqref{eq:c2}, define
\begin{align}
 L&=(y+z)c_1-c_2
     =4yz(y+z)-15xyz+2x^2(y+z),\label{eq:L}\\
 J&=zq'(y)+yq'(z)
     =3yz(y+z)-12xyz+2x^2(y+z).\label{eq:J}
\end{align}
These expansions give the identity
\begin{equation}\label{eq:J-L}
 J-\frac34L
 =-\frac34xyz+\frac12x^2(y+z)=\frac14xQ.
\end{equation}
Set
\begin{equation}\label{eq:Theta-B}
 \Theta=(y+z)u-v-\frac{L}{16}E
        =zq(y)\partial_y+yq(z)\partial_z-\frac{L}{16}E,
 \qquad
 B=4\frac{f}{x}w^6\,\iota_\Theta\vol.
\end{equation}
The quotient \(f/x\) is a polynomial.

\begin{lemma}\label{lem:primitive}
The three-form \(B\) belongs to \((A_f^3)_{28}\), and
\(\dd B=fa\).
\end{lemma}

\begin{proof}
The definition of \(L\) gives
\[
 \Theta(f)=\bigl((y+z)c_1-c_2-L\bigr)f=0.
\]
Thus \(\dd f\wedge B=0\) by \eqref{eq:contraction}.
The field \(\Theta\) has coefficient degree four, so the total
degree of \(B\) is \(15+6+4+3=28\).
Since \(L\) has degree three,
\[
 \Div(\Theta)=J-\frac7{16}L,\qquad
 \Theta(x)=-\frac{L}{16}x,\qquad
 \Theta(w)=-\frac{L}{16}w.
\]
Put \(G=f/x\). Differentiating \(f=xG\), using
\(\Theta(f)=0\), gives \(\Theta(G)=LG/16\). Hence
\[
 \Theta(Gw^6)=-\frac5{16}LGw^6.
\]
The product rule for divergence and \eqref{eq:J-L} now give
\begin{align*}
 \dd B
  &=4\bigl(\Theta(Gw^6)+Gw^6\Div\Theta\bigr)\vol\\
  &=4Gw^6\left(J-\frac{12}{16}L\right)\vol
    =xGQw^6\vol=fa.
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:bases} gives freeness and the stated exponents;
the reducedness and essentiality were checked after
\eqref{eq:general-f}. Lemmas~\ref{lem:target-nonzero} and
\ref{lem:primitive} satisfy every hypothesis of
Lemma~\ref{lem:transgression}, with \(k=12,d=16\). Therefore
\[
 d_2[B]=\frac{12}{16}[a]=\frac34[a]\ne0.
\]
The eigenvalue is
\(\exp(-2\pi i\cdot12/16)=i\), by \eqref{eq:limit}.
\end{proof}

\section{A family in every degree divisible by four}\label{sec:family}

\begin{theorem}\label{thm:family}
Let \(m\ge8\) be divisible by four, and let
\(a_1,\ldots,a_m\in\C\) be pairwise distinct. Define \(p,f,d\) by
\eqref{eq:general-f}, and put
\[
 j=\frac{3m}{4},\qquad k=j+6=\frac{3d}{4},\qquad
 a=Qw^j\vol,
\]
where \(Q=2x(y+z)-3yz\). The arrangement is essential and free,
with central exponents \((1,3,4,m)\). There is a class
\([B]\in E_2^{1,1}(f)_k\), represented by a polynomial three-form
of total degree \(d+k\), such that
\[
 d_2:E_2^{1,1}(f)_k\longrightarrow E_2^{3,0}(f)_k,\qquad
 d_2[B]=\frac34[a]\ne0
\]
at eigenvalue \(i\).
\end{theorem}

\begin{proof}
Freeness and essentiality follow from Section~\ref{sec:fields}.
We first prove that \([a]\ne0\).
The boundary multiplier spaces in \eqref{eq:multipliers} are
\begin{equation}\label{eq:family-degrees}
 h_U\in S_j,\qquad h_V\in S_{j-1},\qquad
 h_T\in S_{3-m/4}.
\end{equation}
For \(m\ge12\), use the functional on \(S_{j+2}\)
\[
 \ell_m(b)=[yzw^j]b+[xzw^j]b.
\]
Equations~\eqref{eq:divU} and \eqref{eq:divV} preserve the exponent
of \(w\). Only \(h_U=w^j\) can contribute to \(\ell_m\), and
\[
 \Div(w^jU)
  =\frac d4(4\Div u-3c_1)w^j,
  \qquad
 4\Div u-3c_1=-3yz+3x(y+z)-2x^2.
\]
Its selected coefficients cancel. All \(h_V\) have \(w\)-degree
at most \(j-1\), so their pairing is zero. When \(m=12\), the
remaining multiplier \(h_T\) is constant, and
\eqref{eq:divT} is a multiple of \(p_w\), which depends only on
\(x,w\). When \(m\ge16\), its multiplier space is zero by
\eqref{eq:family-degrees}. This exhausts all boundaries, while
\(\ell_m(Qw^j)=-1\).

For \(m=8\), write \(s=\sum_{\nu=1}^8a_\nu\), so
\[
\begin{aligned}
 p&=w^8-sxw^7+\text{terms of \(w\)-degree at most six},\\
 p_w&=8w^7-7sxw^6+\text{terms of \(w\)-degree at most five}.
\end{aligned}
\]
Replace the functional by
\begin{equation}\label{eq:ell8}
 \ell_8(b)=[yzw^6]b+[xzw^6]b+\frac{7s}{8}[zw^7]b.
\end{equation}
The \(U\)- and \(V\)-boundaries have \(w\)-degree at most six and
five, respectively, so the previous calculation still annihilates
them. For \(h_T=x\) or \(h_T=w\), the divergence depends only on
\(x,w\); for \(h_T=y\), it is \(4yp_w\), with none of the selected
monomials. For \(h_T=z\), it is \(4zp_w\), and the pairing is
\[
 -28s+\frac{7s}{8}\,32=0.
\]
These four inputs span \(S_1\). Finally,
\(\ell_8(Qw^6)=-1\), since \(Qw^6\) has no \(zw^7\) term.
Thus \([a]\ne0\) also for arbitrary distinct slopes at \(m=8\).

For all the stated \(m\), use \(L,J\) from
\eqref{eq:L}--\eqref{eq:J}, and set
\[
 G=\frac f x,\qquad
 \Theta=(y+z)u-v-\frac LdE,\qquad
 B=4Gw^j\iota_\Theta\vol.
\]
The identity \(\Theta(f)=0\) follows as in
Lemma~\ref{lem:primitive}. The degree is
\[
 \deg B=(d-1)+j+4+3=d+k.
\]
Directly,
\[
 \Div\Theta=J-\frac7dL,\quad
 \Theta(x)=-\frac Ld x,\quad
 \Theta(w)=-\frac Ld w,\quad
 \Theta(G)=\frac LdG,\quad
 \Theta(Gw^j)=\frac{1-j}{d}LGw^j.
\]
Consequently
\[
 \dd B
  =4Gw^j\left(J-\frac{j+6}{d}L\right)\vol
  =4Gw^j\left(J-\frac34L\right)\vol
  =fa.
\]
Since \(\dd f\wedge B=0\) and \(0<k=3d/4<d\),
Lemma~\ref{lem:transgression} gives the claimed nonzero differential.
Its eigenvalue is \(\exp(-2\pi i\cdot3/4)=i\).
\end{proof}

\section{Consequences for degeneration and top computability}
\label{sec:consequences}

\begin{corollary}\label{cor:conjectures}
Conjectures~1.1 and~3.8 of Dimca and Sticlaru \cite{DS17} are false.
Every arrangement in Theorem~\ref{thm:family} is a counterexample to
both conjectures.
\end{corollary}

\begin{proof}
Conjecture~1.1 asserts \(E_2\)-degeneration for hyperplane arrangements
and for free locally quasihomogeneous hypersurfaces. The arrangements
in Theorem~\ref{thm:family} belong to both classes by
Section~\ref{sec:fields}, and their displayed \(d_2\) is nonzero.

We verify the dimension condition in Conjecture~3.8 explicitly.
Let \(f\) be any member of that family, let \(k=3d/4\), and let
\(\lambda=i\). In dimension three and for \(k<d\),
\((k,1)\)-top computability requires
\begin{equation}\label{eq:top-required}
 \dim E_2^{3,0}(f)_k+\dim E_2^{2,1}(f)_k
       =\dim H^3(\mathcal F_f,\C)_i
\end{equation}
and vanishing of the top-degree limit terms with \(t>1\)
\cite[Definition~3.6]{DS17}.
For arrangements, that vanishing holds by
\cite[Corollary~3.4]{DS17}. Together with \eqref{eq:limit} and the
first-quadrant support of the limit \cite[(2.10)]{DS17}, it gives
\begin{equation}\label{eq:top-limit}
 \dim H^3(\mathcal F_f,\C)_i
       =\dim E_\infty^{3,0}(f)_k+\dim E_\infty^{2,1}(f)_k.
\end{equation}
Let \(r\ge1\) be the rank of the nonzero differential
\(d_2:E_2^{1,1}(f)_k\to E_2^{3,0}(f)_k\).
There is no outgoing differential from \(E_2^{3,0}(f)_k\),
since it would have total form degree five. Thus
\[
 \dim E_3^{3,0}(f)_k=\dim E_2^{3,0}(f)_k-r.
\]
Every later-page term is a subquotient of the corresponding earlier
term. Applying this at both positions and using
\eqref{eq:top-limit} yields
\[
 \dim E_2^{3,0}(f)_k+\dim E_2^{2,1}(f)_k
 \ge \dim H^3(\mathcal F_f,\C)_i+r
 \ge \dim H^3(\mathcal F_f,\C)_i+1.
\]
This contradicts \eqref{eq:top-required}, which Conjecture~3.8
requires for every \(k\).
\end{proof}

\begin{corollary}\label{cor:sharp}
For each arrangement in Theorem~\ref{thm:family}, at \(k=3d/4\),
\[
 E_2(f)_k\ne E_3(f)_k=E_\infty(f)_k.
\]
Hence the \(E_3\) degeneration-page bound for essential reduced
arrangements in four variables is attained by free arrangements.
\end{corollary}

\begin{proof}
The arrangements are essential and reduced, so
\cite[Theorem~1]{Saito19} gives \(E_3\)-degeneration for the
microlocal pole order spectral sequence. Its complex allows
\(\partial_t^{-1}\) in \eqref{eq:complex}.
Multiplying the exponent-\(b\) summand by \((-1)^b\) identifies
Saito's plus-sign convention for \(\dd f\wedge\)
\cite[\S1.1]{SaitoRoots} with
\eqref{eq:complex}, preserving the filtration.
In fixed degree \(0<k<d\), a term with exponent \(b<0\) would
have coefficient in \(\Omega^j_{k+bd}\). This space is zero because
\(k+bd<0\). The ordinary and microlocal filtered complexes therefore
coincide in this degree, and the same \(E_3\)-degeneration holds for
the ordinary sequence. Theorem~\ref{thm:family} supplies the strict
change from \(E_2\) to \(E_3\).
\end{proof}

\medskip
\noindent
Zhili College, Tsinghua University, Beijing 100084, China\par
\noindent\textit{Email address:}\ \href{mailto:tangqy24@mails.tsinghua.edu.cn}
 {\texttt{tangqy24@mails.tsinghua.edu.cn}}
\end{document}